\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,microtype,xcolor}
\definecolor{sea}{HTML}{006864}
\definecolor{rust}{HTML}{AA4218}
\definecolor{band}{HTML}{DCEFEA}
\usepackage[hcentering,width=150mm,height=233mm,headheight=14pt,headsep=8mm,footskip=12mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{deep}{HTML}{123F59}
\definecolor{citegreen}{HTML}{005C5A}
\hypersetup{pdftitle={Arithmetic Sources, Chirality and Minimal Orthogonal Realizations in the Complex Geometry of Integers},pdfauthor={Rui Hao},pdfsubject={Complex Geometry of Integers XLVI},colorlinks=true,citecolor=citegreen,urlcolor=citegreen,linkcolor=deep}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\mathrm d}
\newcommand{\trp}{\mathsf T}
\newcommand{\eps}{\varepsilon}
\newcommand{\gmet}{\mathcal G}
\DeclareMathOperator{\Ad}{Ad}
\begin{document}
\title[Arithmetic sources and orthogonal realizations]{Arithmetic Sources, Chirality and Minimal\\ Orthogonal Realizations in the Complex\\ Geometry of Integers}
\author{Rui Hao}
\date{}
\dedicatory{\upshape This is the forty-sixth paper in the series \emph{Complex Geometry of Integers}.}
\begin{abstract}
We construct three families of triangular connections on the plane punctured
at the Gaussian integers. The divisor weights are sums of characters evaluated at ratios of
covering degrees. In a class of channelwise first-order responses, Dirichlet
minimization with a curvature penalty forces a common choice of complex
orientation. A specified exhaustion gives the meromorphic connections.
For each monodromy representation the least complex dimension of an
orthogonal realization containing it as a subquotient is five. Preserving
all relations among loop actions raises the minimum to six. For the
underlying real representation the two minima are ten and twelve, even
when the ambient space has no prescribed complex structure. Every
five-dimensional complex realization has an extra commutator shear.
For one family, ratios of these shears at three marked punctures recover
the complex parameter after calibration at zero.
\end{abstract}
\maketitle

\noindent\textbf{\color{deep}Two holes with the same gate.}
The integers \(841=29^2\) and \(10081=17\cdot593\) both lie in
\(1+840\Z\). At each hole assign a weight \((a/b)^{\ii t}\) to every
ordered factorization \(ab\) with \(a,b>1\). Dividing the sum by its
value at zero gives the respective functions
\[
              1,\qquad \cos\bigl(t\log(593/17)\bigr).
\]
At \(t=\pi/(2\log(593/17))\), about \(0.44223105\), the two contributions
at the second hole cancel. In the system below this cancellation splits
a Jordan block of size three into blocks of sizes two and one.
The same cosine can be measured by a loop word acting as the identity
on the original three coordinates for \emph{every} \(t\). The measurement
takes place in the additional coordinates required by an orthogonal
realization.

\section{The two realization problems}
Consider the oriented plane \(X=\C\setminus\Z[\ii]\) with a fixed
base point \(o\). We ask which of the transport laws generated by
four types of arithmetic sources can minimize a field energy, and how
many normal directions a metric needs to realize that transport.
The three source lists, denoted by \(U,r,g\), are given in
Section~\ref{sec:sources}. The parameter belongs to
\(\mathcal T=\{t\in\C:|\operatorname{Im}t|<1\}\). All connections
and holonomy groups are taken at fixed \(t\).

For a representation \(\rho\) of \(\pi_1(X,o)\) on \(E\), an
\emph{orthogonal realization} means a representation \(\widehat\rho\)
on a space \(W\) preserving a nondegenerate symmetric bilinear form,
with invariant subspaces \(N\subset S\subset W\) and
\(S/N\simeq E\) equivariantly. We say that it \emph{preserves all
relations} if \(\ker\widehat\rho=\ker\rho\). Equivalently, two words
induce the same transformation upstairs exactly when they do so on \(E\).
This concerns equality of linear actions, irrespective of whether
the corresponding loops are homotopic. We use complex bilinear forms
over \(\C\). Over \(\R\) the prescribed representation is the realification
of \(\rho\).

\begin{theorem}\label{thm:overview}
For any of the three source lists and any \(t\in\mathcal T\), the
following statements hold.
\begin{enumerate}
\item In sufficiently large finite windows the minimizers of
\eqref{eq:energy} have the unique Dirichlet potentials. Their four
response coefficients are either all \(+\ii\) or all \(-\ii\).
The holomorphic choice \(-\ii\) gives \eqref{eq:limit} in the limit.
\item For the resulting monodromy on \(E=\C^3\), the least dimensions
of orthogonal realizations are as follows.
\[
\begin{array}{lcc}
\toprule
\text{Requirement}&\text{Complex}&\text{Real}\\
\midrule
\text{Invariant subquotient}&5&10\\
\text{Invariant subquotient and all relations}&6&12\\
\text{Invariant subspace}&6&12\\
\bottomrule
\end{array}
\]
All bounds are attained by normal parallel transport for explicit
pseudo-Riemannian metrics.
\item In every complex realization of dimension five, a specific
word in \(\ker\rho\) acts by a nonzero shear. In family \(r\), the
relative shears of three words, calibrated at \(t=0\), determine \(t\).
\end{enumerate}
\end{theorem}

The first assertion follows from Theorems~\ref{thm:orientation}
and~\ref{thm:limit}. Sections~\ref{sec:metric} and~\ref{sec:min}
give the metrics and sharp lower bounds. Section~\ref{sec:recover}
computes the shears. The normal dimensions exclude the two real
directions of \(X\).

The construction uses the classical Dirichlet problem \cite{Evans},
connections and parallel transport \cite{KN}, and nonresonant regular
singular systems \cite{IY}. Two familiar constructions underlie the upper
bounds. Pairing a representation with its dual gives a split orthogonal
representation. The stabilizer of an isotropic two-plane in an
orthogonal group also contains a two-step nilpotent group whose bracket
takes values in an exterior square (cf.\ the graded Lie algebra
description in \cite{CS}). The issue here is whether the given
arithmetic loops necessarily detect that bracket in \emph{every}
minimal realization, and whether an extra real dimension could eliminate
it. Earlier work in this series studies holonomy for projections built from
divisor sums \cite{H33}. The loops used here also occur in the reconstruction
problem of \cite{CGI45}. Here the data are operators in a larger
orthogonal representation. We derive the recovery formula directly.

\section{Arithmetic sources and their responses}\label{sec:sources}

Write \(\Lambda=\Z[\ii]\) and \(A_v=v\Lambda\) for \(v\in\Lambda\setminus\{0\}\).
An intermediate lattice
\[
       A_v\subsetneq H\subsetneq\Lambda,\qquad
       m=[\Lambda:H],\quad n=[H:A_v]
\]
gives a factorization of the covering
\(\C/A_v\to\C/\Lambda\) with successive degrees \(n,m\). In family
\(g\) take all such \(H\) stable under multiplication by \(\ii\).
In \(r\) take only \(H=d\Lambda\) for positive rational integers \(d\).
Family \(U\) uses the rule for \(r\) on the real axis and the empty
list elsewhere. Define
\begin{equation}\label{eq:weights}
 b_t(v)=\sum_H\exp\!\left(\frac{\ii t}{2}\log\frac mn\right),
 \qquad b_t(0)=0 .
\end{equation}
Logs of positive reals are real. Thus \(b_0\) counts the permitted
factorizations. In \(g\), every \(H\) is a principal ideal
\(\alpha\Lambda\), so \(v=\alpha\beta\) with both factors nonunits,
modulo \((\alpha,\beta)\sim(u\alpha,u^{-1}\beta)\) for units \(u\).
The ratio of lengths is \(|\alpha|/|\beta|\). In \(r\), replace
\(\alpha\) by \(d>1\), retaining the condition \(|\beta|>1\).
For \(U,r\) on positive integers, this gives the rule in the opening
example.

Set \(M=840,\ s=1,\ h=12\). Use the following four measures, with
coincident sources kept in their own channels.
\[
\begin{array}{cll}
\toprule
\text{Channel}&\text{Position}&\text{Weight}\\
\midrule
G\ \text{(gate)} &s+M j,\quad j\in\Z &1\\
L\ \text{(left)}&v+h&b_0(v)\\
C\ \text{(center)}&v&b_t(v)\\
R\ \text{(right)}&v-h&b_0(v)\\
\bottomrule
\end{array}
\]
The ordered ratios in \eqref{eq:weights}, the shifts, and the choice
of a gate are data of the problem.

\subsection{Action on affine functions}
Let \(k,\ell,b,r_+\) be the response one-forms of \(G,L,C,R\).
On an auxiliary affine plane prescribe
\[
  \dd u=-k+\ell u,\qquad \dd v=-b u+(\ell+r_+)v .
\]
In particular the right action changes the second scale relative
to the first. Requiring \(Y_1+uY_2+vY_3\) to stay constant along
these motions for every initial point gives
\begin{equation}\label{eq:K}
 \dd Y=K Y,\qquad K=
 \begin{pmatrix}0&k&0\\0&-\ell&b\\0&0&-\ell-r_+\end{pmatrix}.
\end{equation}
We prescribe this action on the fiber. Its noncommuting components
will constrain the responses.

\subsection{The response class}
Take \(\star\dd x=\dd y,\ \star\dd y=-\dd x\) for \(z=x+\ii y\).
Assume each response depends pointwise only on the differential of
its own scalar potential, is differentiable at zero, and is equivariant
under translations, positive dilations and rotations of the plane.
For real potentials, dilation equivariance gives positive homogeneity
of degree one on covectors. Differentiating at zero then gives linearity.
A real two-by-two matrix commuting with rotations is a linear
combination of \(I,\star\). Applying this to real and imaginary parts
and extending complex linearly to complex potentials gives two complex
coefficients per channel. Normalize the counterclockwise integral
for \(\log|z|\) to one. This fixes the coefficient of \(\star\) and
leaves exactly
\begin{equation}\label{eq:response}
      \eta_j=\frac{\star\dd\Phi_j+\lambda_j\dd\Phi_j}{2\pi},
       \qquad \lambda_j\in\C,\quad j\in\{G,L,C,R\}.
\end{equation}
We set \((k,\ell,b,r_+)=(\eta_G,\eta_L,\eta_C,\eta_R)\).
The direction selected below is conditional on this response class.

\section{The normal connection of a metric}\label{sec:metric}
Let \(W\) carry a nondegenerate symmetric complex bilinear form \(Q\).
Write \(H=\operatorname{Re}Q\) on the underlying real space. For a
one-form \(B\) with \(B^\trp Q+QB=0\), put on the product of the base
and \(W\) the metric
\begin{equation}\label{eq:metric}
 \gmet_{(z,w)}((X,V),(Y,Z))
  =g_0(X,Y)+H(V-B_Xw,Z-B_Yw),
\end{equation}
where \(g_0\) is Euclidean. It is nondegenerate by the triangular
change of variables \((X,V)\mapsto(X,V-B_Xw)\). For any candidate
\(K\) use the choice
\begin{equation}\label{eq:double}
 W_6=E\oplus E^*,\quad
 Q((u,p),(v,r))=p(v)+r(u),\quad
 B_6=\operatorname{diag}(K,-K^\trp).
\end{equation}
The real vertical signature is \((6,6)\).

\begin{proposition}\label{prop:metric}
The zero section is totally geodesic and its Levi-Civita normal
connection is \(D=\dd-B\). In \eqref{eq:double}, if the transport
for \eqref{eq:K} along a path is \(T\), its normal transport is
\(T\oplus T^{-\trp}\), with \(T^{-\trp}=(T^{-1})^\trp\).
\end{proposition}
\begin{proof}
Fiber reflection \(w\mapsto-w\) is an isometry fixing precisely
the zero section, so geodesic uniqueness gives total geodesy.
At that section the normal space is vertical. For constant vertical
vectors \(u,v\) and a base vector field \(X\) extended independently
of \(w\), the Koszul formula gives
\[
 2H(\nabla^\perp_Xu,v)
 =-H(B_Xu,v)+H(B_Xv,u)=-2H(B_Xu,v).
\]
The first assertion follows by nondegeneracy and the Leibniz rule.
Differentiating \(T^{-\trp}\) along the path proves the second.
\end{proof}

Thus normal transport realizes the original equation on a parallel
subspace for every candidate. Its curvature on that subspace is
\(F_E=-\dd K+K\wedge K\), and the full normal curvature in
\eqref{eq:double} is \(\operatorname{diag}(F_E,-F_E^\trp)\).
The intrinsic metric \(g_0\) on the zero section stays flat.
For a fixed base path and an initial fiber value, a free terminal
fiber value in the energy of \eqref{eq:metric} yields \(D_s^2w=0\)
and \(D_sw=0\) at the terminal point, by integration by parts.
Consequently the unique stationary lift has \(D_sw=0\) throughout.
Indefiniteness precludes interpreting this argument as minimization
of the path energy.

\section{A variational selection of chirality}
Retain labels \(|v|\le N\) before applying the shifts, and gate positions
\(|s+Mj|\le N\). Work in the disk \(\Omega=\{|z|<N^3\}\) for \(N\ge100\).
Smooth each retained point mass by a radial \(C^\infty\) probability
density of radius at most \(\eps_N<1/4\), supported strictly inside its disk.
Denote the resulting densities by \(\mu_j\), and let \(\Omega_0\)
exclude the closed source disks. Minimize over smooth zero-boundary
potentials and constant coefficients \(\lambda_j\) the functional
\begin{equation}\label{eq:energy}
 \mathcal S=\sum_j\left(\frac1{4\pi}\int_\Omega|\nabla\Phi_j|^2\,\dd A
  +\operatorname{Re}\int_\Omega\overline{\Phi_j}\mu_j\,\dd A\right)
  +\beta\int_{\Omega_0}P(F^\perp)\,\dd A,\qquad \beta>0 .
\end{equation}
Here \(F^\perp\) is normal curvature from \eqref{eq:double} evaluated
on an oriented orthonormal frame of the base. Use either its squared
norm for an auxiliary positive definite inner product or its rank.
The latter choice needs no such inner product but sacrifices continuity.
The scalar term uses the usual real and imaginary parts separately.

\begin{theorem}\label{thm:orientation}
For each family the minimizers have
\(\Delta\Phi_j=2\pi\mu_j\) and
\(\lambda_G=\lambda_L=\lambda_C=\lambda_R\in\{-\ii,+\ii\}\).
Both choices attain the same minimum.
\end{theorem}
\begin{proof}
The zero-boundary Poisson solutions exist by the disk Green formula.
Subtracting the value of each scalar functional at its solution leaves
\(1/(4\pi)\) times the integral of the squared gradient of the difference,
by integration by parts. All responses at these solutions are closed
on \(\Omega_0\). For common \(-\ii\) they have type \((1,0)\), and for
common \(+\ii\) type \((0,1)\). In each case \(K\wedge K=0\).
This attains the scalar lower bound. Conversely every minimizer must
use these unique potentials and have \(F_E=0\) throughout \(\Omega_0\),
since nonvanishing at one point persists on an open set.

For a unit source at \(a\) in the disk of radius \(R=N^3\), the
potential outside its smoothing disk and twice its complex derivative are
\begin{equation}\label{eq:green}
 \log\left|\frac{R(z-a)}{R^2-\bar a z}\right|,\qquad
 \frac1{z-a}+\frac{\bar a}{R^2-\bar a z}.
\end{equation}
Indeed the first expression vanishes on the boundary, has the required
logarithmic singularity and is harmonic in the source variable away
from \(z\), so radial averaging preserves it. In particular the complex
derivatives extend meromorphically across the source disks.

Multiplication in \eqref{eq:K} shows that the three entries \(12,13,23\)
of \(K\wedge K\) require respectively
\(\ell\wedge k=k\wedge b=b\wedge r_+=0\).
For the real potentials \(L,G\), set
\(A=\det(\nabla\Phi_L,\nabla\Phi_G)\) and
\(B=\langle\nabla\Phi_L,\nabla\Phi_G\rangle\). The first equality gives
\[
  (1+\lambda_L\lambda_G)A+(\lambda_L-\lambda_G)B=0 .
\]
Writing \(f_j=2\partial_z\Phi_j\) gives
\(f_L\overline{f_G}=B+\ii A\). The ratio \(f_L/f_G\) is nonconstant.
In \(U,r\) the left source at \(61\) comes from \(49=7^2\), and in \(g\)
the left source at \(9+4\ii\) comes from \(-3+4\ii\), a prime square
up to a unit. In each case the gate has no pole there and has a pole
at \(1\). Thus the open mapping theorem gives linear independence of
\(A,B\) over the constants, by dividing by \(|f_G|^2\) off its zeros.
It follows that \(\lambda_L=\lambda_G=\pm\ii\).

The center has weight one for every \(t\) at \(25\) in \(U,r\) and
at \(3+4\ii=(2+\ii)^2\) in \(g\). Hence both
\(\partial_z\Phi_C\) and \(\partial_{\bar z}\Phi_C\) have nonzero
principal parts in their respective variables, even for complex \(t\).
For gate sign \(-\ii\), the equality \(k\wedge b=0\) forces the
\((0,1)\) part of \(b\) to vanish off the isolated zeros of \(k\).
Its coefficient is \((\lambda_C+\ii)\partial_{\bar z}\Phi_C/(2\pi)\),
so \(\lambda_C=-\ii\). Now \(b\wedge r_+=0\) gives the same sign
for \(R\), whose potential is nonconstant by the reflected left source.
For sign \(+\ii\) interchange the two types. This proves necessity.
\end{proof}

The holomorphic convention selects \(-\ii\). If all four infinitesimal
actions were diagonal, every wedge commutator would vanish, and the last
term of \eqref{eq:energy} would impose no choice of signs at the Poisson
solutions.

\begin{proposition}\label{prop:blind}
For \eqref{eq:double}, fix any smooth potentials. A continuous scalar
of the metric, natural under local isometries and depending on a finite
jet, takes the same values on the zero section for all the choices of
\(\lambda_j\), provided it is defined also on the diagonal limits below.
\end{proposition}
\begin{proof}
For \(u>0\), the fiber map with matrix
\(S_u\oplus S_u^{-\trp}\), \(S_u=\operatorname{diag}(u^2,u,1)\),
preserves \(H\) and fixes the zero section pointwise. It sends the
metric to the one obtained by conjugating \(K\) by \(S_u\).
Both off-diagonal entries acquire a factor \(u\), so all finite jets
converge to the diagonal model as \(u\downarrow0\). Continuity and
naturality give equality with that limit. Changes in the diagonal
entries as the coefficients vary are exact diagonal one-forms
\(\dd D_0\) by \eqref{eq:response}. The fiber map
\(\exp D_0\oplus\exp(-D_0^\trp)\) implements this change isometrically
in \eqref{eq:metric}. This proves the claim.
\end{proof}
This explains the use of extra positive definite data or a discontinuous
rank in the curvature term. The assertion does not apply to the curvature
tensor itself or to nonlocal loop actions.

\section{Passage to the infinite sources}
For \(U\) take \(m=2\) and one positive representative \(v\)
of each nonzero real orbit under sign. For \(r,g\) take \(m=4\)
and one representative of each nonzero orbit under multiplication
by units. Define
\[
 B_t(z)=\sum_{[v]}b_t(v)\frac{m z^{m-1}}{z^m-v^m},
 \qquad
 A(z)=\frac{\pi}{M}\cot\!\left(\frac{\pi(z-s)}{M}\right).
\]
The weights are constant on the designated orbits.

\begin{theorem}\label{thm:limit}
Let \(\eps_N\to0\). The minimizing responses with coefficient
\(-\ii\) converge locally uniformly on \(X\times\mathcal T\) to
\begin{equation}\label{eq:limit}
 (k,\ell,b,r_+)=\frac{\dd z}{2\pi\ii}
 \left(A(z),B_0(z-h),B_t(z),B_0(z+h)\right).
\end{equation}
The resulting connection is flat on \(X\), and transport converges
along each fixed piecewise smooth path in \(X\).
\end{theorem}
\begin{proof}
On \(|\operatorname{Im}t|\le\delta<1\), the sum
\(\sum_{[v]} |v|^{-m}\sup_t |b_t(v)|\) is finite.
Indeed a factorization \(v=\alpha\beta\) contributes at most
\(|\alpha|^{-m+\delta}|\beta|^{-m+\delta}\).
For \(U\) the two positive integer sums converge since \(2-\delta>1\).
For \(r,g\) the two Gaussian sums over nonunits converge since
\(4-\delta>2\). Grouping the first fractions of \eqref{eq:green}
by complete orbits gives the displayed kernel by logarithmic
differentiation of \(z^m-v^m\), with \(z\) replaced by the shifted
argument where appropriate. The grouped tails converge normally on
compact sets off the poles. The symmetric partial fraction expansion
of cotangent gives the gate limit, since cutting by actual positions
instead of by \(|j|\) differs by at most two endpoint terms tending
to zero.

On a fixed compact set each image term in \eqref{eq:green} is
\(O((N+h)/N^6)\). The sum of absolute source weights at retained
labels is \(O(N^m)\) by the preceding estimate, and there are \(O(N)\)
gate positions. Thus the image terms disappear. Multiplying the
complex derivatives \(2\partial_z\Phi_j\) by
\(\dd z/(2\pi\ii)\) gives the selected responses. Flatness follows
from holomorphicity in one variable. The integral equation along a
fixed path gives convergence of transport by the usual Gronwall bound.
\end{proof}

For a hole \(v\), set \(\eps_v=\mathbf1_{s+M\Z}(v)\),
\(a_v=b_0(v-h)\) and \(c_v=b_0(v+h)\). Write
\begin{equation}\label{eq:residue}
 R_v=\begin{pmatrix}0&\eps_v&0\\0&-a_v&b_t(v)\\
 0&0&-a_v-c_v\end{pmatrix}.
\end{equation}
In the smooth models with a common sign the wedge term vanishes even
inside the source disks. Since
\(\dd\star\dd\Phi_j=2\pi\mu_j\dd A\), their curvatures on \(E\)
tend distributionally on the plane to \(-\sum_v R_v\delta_v\),
where \(\delta_v\) denotes a unit point mass as a two-current.
This uses local finiteness and involves no products of singular
curvature distributions.

\begin{proposition}\label{prop:cutoff}
In family \(g\), keeping all left sources with \(|h+v|<R\) in the
Dirichlet disk of radius \(R\) can fail to give \eqref{eq:limit}.
The real part of the left complex gradient at \(z=h\) diverges to
positive infinity under this rule.
\end{proposition}
\begin{proof}
Choose the smoothing disks small enough to stay in the disk of radius
\(R\). Pair \(v=x+\ii y\) with \(-v\), taking \(x\ge0\), and put
\(D=R^2-h^2\). When only \(h-v\) occurs, its contribution before
weighting has real part
\[
 \frac{(R^2-|h-v|^2)(Dx+h|v|^2)}{|v|^2|D+hv|^2}>0
\]
by \eqref{eq:green}. When both occur the direct terms cancel.
The real part of the image sum is
\[
 \operatorname{Re}\frac{2h(D+v^2)}{D^2-h^2v^2}
 \ \ge\ \frac{2h(D-|v|^2)}{D^2+h^2|v|^2}>0.
\]
Indeed on \(|w|=|v|^2<D\) the real part of
\((D+w)/(D^2-h^2w)\) is increasing in \(\operatorname{Re} w\),
as follows by rationalization for \(R>2h\). For \(|v|\le R/2\)
the lower bound is at least a positive constant times \(h/R^2\).

The total center count \(\sum_{0<|v|\le R/2}b_0(v)\) is
\(\gg R^2\log R\). Take \(2^j\le|\alpha|<2^{j+1}\) and
\(1<|\beta|\le R/2^{j+2}\) in \eqref{eq:weights}. For all
\(2\le j\le \lfloor\log_2 R\rfloor-5\) these ranges contain
\(\gg 2^{2j}\) and \(\gg R^2/2^{2j}\) lattice points by the
elementary disk count (cover by unit squares). Each pair contributes
with multiplicity correction four for units. Summation proves divergence.
The left gradient is holomorphic on \(|z-h|\le1/4\), since the
label zero has no source. Its circular mean therefore rules out
uniform convergence even on the circle \(|z-h|=1/4\) in \(X\).
\end{proof}

\section{Three elementary monodromies}\label{sec:loops}
Fix for each marked hole \(v\) a path from \(o\) to a small circle,
one counterclockwise turn and the reverse path. Write \(T_v\)
for the resulting matrix. Products act on columns from right to left,
and \([A,B]=ABA^{-1}B^{-1}\). We use the same notation for a loop
and its image when the representation is specified. Set \(q=\ee^{-1}\).

\begin{lemma}\label{lem:local}
The matrix \(T_v\) is upper triangular and conjugate by an upper
triangular matrix to \(\exp R_v\). Its diagonal is
\((1,q^{a_v},q^{a_v+c_v})\).
When \(a_v=0\) and \(\eps_v=1\), its entry \(x_v=(T_v)_{12}\)
is nonzero and independent of \(t\). When \(c_v=0\),
\begin{equation}\label{eq:access}
 y_v=\frac{(T_v)_{23}}{(T_v)_{33}}=f_v b_t(v)
\end{equation}
for a nonzero \(f_v\) depending on the path and family but independent
of \(t\).
\end{lemma}
\begin{proof}
The singular term at \(v\) is \(A\,\dd z/(z-v)\), with
\(A=R_v/(2\pi\ii)\). All eigenvalue differences of \(A\) are
purely imaginary. For clarity, if the regular part in \(w=z-v\)
is \(\sum_{j\ge0}K_jw^j\dd w\), the local gauge \(H(w)\) in a
fundamental solution \(H(w)w^A\) satisfies
\[
  H_0=I,\qquad
  (nI-\operatorname{ad}_A)H_n=\sum_{j=0}^{n-1}K_jH_{n-1-j}.
\]
The inverses preserve upper triangular matrices and have norm
\(\le C/n\) for \(n\ge1\), by the spectral condition and a Neumann
series for large \(n\). The series converges by comparison with
\(u'=C(\sum\|K_j\|w^j)u,\ u(0)=1\). Thus continuation around the
circle and transport along the access path give the stated conjugacy.

The upper left two-by-two system does not depend on \(t\).
For \(a_v=0,\eps_v=1\), its monodromy is conjugate to a nonidentity
unipotent upper triangular matrix. For the lower two-by-two system,
\(\xi=Y_2/Y_3\) with \(Y_3\ne0\) satisfies
\(\dd\xi=b+r_+\xi\). When \(c_v=0\), the integrating factor
\(f(z)=\exp(-\int_o^z r_+)\), continued along the chosen access,
is regular and nonvanishing near \(v\) and returns to one at \(o\).
In \(\dd(f\xi)=fb\) the integrals on the access paths cancel.
The circle integral gives \eqref{eq:access} with \(f_v=f(v)\).
\end{proof}

For the following loops \(G,L,C\) (now matrices), the positions
are chosen to isolate the actions needed in the dimension argument.
\[
\begin{array}{lccc}
\toprule
\text{Family}& G&L&C\\
\midrule
 U,r &61 & 1 &25\\
 g &9+4\ii &1&3+4\ii\\
\bottomrule
\end{array}
\]
Their tuples \((\eps_v,a_v,b_t(v),c_v)\) are respectively
\((0,1,0,0),(1,0,0,c_1),(0,0,1,0)\).
For \(U,r\), \(61-12=49\), and \(61,73,13,37,11\) are primes.
For \(g\), the norms at \(9+4\ii\) and its right shift are \(97,457\),
both prime, and its left shift is a prime square up to a unit.
The shifts of \(3+4\ii\) have prime norms \(97,241\).
The Gaussian integer \(-11\) is prime since \(11\equiv3\bmod4\).
Here \(c_1=2\) for \(g\) and \(0\) for \(U,r\).

By a simultaneous upper triangular change of basis we can take
\(G=\operatorname{diag}(1,q,q)\). Indeed its lower block is scalar,
and a change of the first row alone removes the two upper entries.
This leaves \(x_1\) and all the \(y_v\) of \eqref{eq:access} unchanged.
For a row \(p\) of length two put
\[
 U(p)=\begin{pmatrix}1&p\\0&I_2\end{pmatrix}.
\]
For any matrix \(T=\left(\begin{smallmatrix}1&*\\0&D_T\end{smallmatrix}\right)\),
\([U(p),T]=U(p-pD_T^{-1})\). Direct multiplication therefore gives
\begin{equation}\label{eq:two}
 P=[G,L]=U(p),\quad D=[P,C]=U(d),\quad
 p=(x,z_0),\quad d=(0,xy_C),\quad x=(\ee-1)x_1 .
\end{equation}
Here \(y_C=y_v\) at the hole for \(C\).
By Lemma~\ref{lem:local}, \(x^2y_C\ne0\). Thus \(P,D\) are
independent commuting translations of the first coordinate, and their
rows span the dual of the lower two-dimensional space.

\section{Sharp orthogonal dimensions}\label{sec:min}
\subsection{Subspaces and subquotients}
An invariant bilinear form on \(E\) must vanish. Indeed invariance
under \(G\) permits only a pairing on the first coordinate.
Invariance under \(L\) then forces that pairing to vanish since
\(x_1\ne0\). The same reasoning holds over \(\R\) because complex
multiplication by \(x_1\) is invertible on the real coordinate plane.
Any embedded copy is therefore totally isotropic, forcing ambient
dimension at least twice the dimension of \(E\).
The double \eqref{eq:double} attains equality and preserves all relations.

In any orthogonal realization the spectrum of the lift of \(G\)
contains \(1,q,q\) over \(\C\), with these multiplicities doubled
over \(\R\). Every isometry of a nondegenerate form is similar to
its inverse transpose. Thus \(q^{-1}\) must occur with the same
multiplicity as \(q\). This proves the bounds five and ten for
subquotients. The eigenvalue \(q\) also precludes a positive definite
real ambient metric in any dimension.

To attain both bounds write \(E=\C\oplus Y\), \(\dim_\C Y=2\),
and \(K=\left(\begin{smallmatrix}0&\alpha\\0&D_0\end{smallmatrix}\right)\).
On \(W_5=\C\oplus Y\oplus Y^*\) put
\begin{equation}\label{eq:five}
 Q_5=\begin{pmatrix}1&0&0\\0&0&I\\0&I&0\end{pmatrix},
 \qquad
 B_5=\begin{pmatrix}0&\alpha&0\\0&D_0&0\\
 -\alpha^\trp&0&-D_0^\trp\end{pmatrix}.
\end{equation}
Then \(B_5^\trp Q_5+Q_5 B_5=0\). For \eqref{eq:limit}
the entire matrix is a holomorphic one-form, so the connection
is flat. Projection onto the first two summands intertwines transport
with \eqref{eq:K}. Proposition~\ref{prop:metric} gives the desired
metric realization, with vertical signature \((5,5)\).
The total real dimensions in \eqref{eq:five} and \eqref{eq:double}
are respectively \(12\) and \(14\).

\subsection{A forced shear in dimension five}
We write hats for lifted loop actions. The lift is evaluated on
a specified loop even if two loops have the same original action.

\begin{theorem}\label{thm:five}
In every five-dimensional complex orthogonal realization the
subquotient is a quotient of the whole space. In an adapted basis
the form, up to a constant multiple, is \(Q_5\). Whenever two
loops have actions \(U(p),U(d)\) on \(E\), their lifted commutator
minus the identity has only one possibly nonzero block, from \(Y\)
to \(Y^*\), equal to
\begin{equation}\label{eq:shear}
 d^\trp p-p^\trp d
   =(p_1d_2-p_2d_1)J,\qquad J=\begin{pmatrix}0&-1\\1&0\end{pmatrix}.
\end{equation}
In particular \([P,[P,C]]\) acts trivially on \(E\) and nontrivially
in every such realization.
\end{theorem}
\begin{proof}
Let \(V_\lambda\) denote the generalized eigenspaces of \(\widehat G\).
Orthogonality pairs \(V_\lambda\) only with \(V_{\lambda^{-1}}\),
and does so perfectly. Indeed the adjoint of \(\widehat G\)
is its inverse, so \((\widehat G-\lambda I)^k\) has adjoint
\((\widehat G^{-1}-\lambda I)^k\), invertible on all other partners.
The subquotient has the full multiplicities of \(1,q\) in \(W\).
By the primary decomposition, \(S\) contains \(V_1\oplus V_q\)
and the quotient map restricts to an isomorphism of this sum onto
\(E\). It follows that \(S^\perp\subset V_q\subset S\).
The image of \(S^\perp\) is invariant and contained in the lower
\(q\)-eigenspace. Invariance under the two rows in \eqref{eq:two}
forces that image to lie in the intersection of their kernels, which
is zero. Thus \(S=W\) and \(N=V_{q^{-1}}\).

Choose the basis on \(V_1\oplus V_q\) by projection to the given basis
on \(E\). Normalize the form on \(V_1\) by an overall scalar and
choose the dual basis of \(V_{q^{-1}}\), giving \(Q_5\).
Any lift of \(U(p)\) then has the form
\[
  L(p,k)=
 \begin{pmatrix}
    1&p&0\\0&I&0\\-p^\trp&kJ-\tfrac12 p^\trp p&I
 \end{pmatrix},\qquad k\in\C .
\]
In fact, pairing the second and third columns of blocks fixes the
last diagonal block, pairing the first and second fixes the first
column, and the second column paired with itself fixes the symmetric
part of the remaining block. Multiplying these matrices gives
\eqref{eq:shear}, independently of the two free skew parts.
For \eqref{eq:two} the determinant equals \(x^2y_C\ne0\).
\end{proof}

For example, with \(p=(1,0)\), \(d=(0,1)\), the lifted commutator
moves \((0,1,0,0,0)^\trp\) to \((0,1,0,0,1)^\trp\).
The last entry disappears in the quotient. This example uses
normalized rows. Formula~\eqref{eq:two} provides the actual nonzero
determinant for the arithmetic system.

\subsection{The missing real dimension}
Theorem~\ref{thm:five} rules out five complex dimensions if all
relations must survive. Its realification alone does not rule out
an eleven-dimensional real realization.

\begin{theorem}\label{thm:real}
Every real orthogonal realization of the realified representation
preserving all relations has dimension at least twelve.
\end{theorem}
\begin{proof}
Suppose \(\dim_\R W\le11\). By the reciprocal multiplicity argument,
\(Y=V_q\) and \(Y'=V_{q^{-1}}\) have dimension four each and
\(R=V_1\) has dimension two or three, with a nondegenerate restriction
\(Q_R\). Any remaining dimension has eigenvalue \(-1\).
The subspace \(S\) contains \(Y\) and projects it isomorphically
onto the original real \(q\)-space.

All conjugates of \(P,D\) by integer powers of \(G\) commute
pairwise on \(E\), since they are translations. The same holds for
their lifts by the hypothesis on kernels. For \(T=\widehat P,\widehat D\)
form \((T-T^{-1})/2\), and project it onto the generalized
\(q^{-1}\)-eigenspace of
\(\Ad_{\widehat G}(X)=\widehat G X\widehat G^{-1}\).
This projection is a real polynomial in \(\Ad_{\widehat G}\) by primary
decomposition. The two resulting endomorphisms commute because they
are linear combinations of the commuting conjugates and their inverses.
Both are skew-adjoint, since \(T^*=T^{-1}\) and conjugation by
\(\widehat G\) preserves skew-adjointness. They preserve \(S,N\)
and induce the original translation increments \(P-I,D-I\).
On the quotient the half-differences equal these increments,
which already have conjugation eigenvalue \(q^{-1}\).

On \(\operatorname{Hom}(V_\lambda,V_\mu)\), conjugation has only
the eigenvalue \(\mu/\lambda\), as seen by triangularization. Thus
the only possible blocks of either endomorphism are
\(Y\to R\to Y'\). Denote these by \(a,-a^\dagger\) for the first
and \(b,-b^\dagger\) for the second, using the perfect pairing
between \(Y,Y'\) and the form on \(R\).
Commutation gives \(a^\dagger b=b^\dagger a\).
Consequently the image of
\[
        Y\longrightarrow R\oplus R,\qquad y\longmapsto(ay,by)
\]
is isotropic for the nondegenerate alternating form
\[
    \omega((u,v),(s,t))=Q_R(u,t)-Q_R(v,s).
\]
Its dimension is at most \(\dim R\le3\). Yet both outputs lie in
\(S\cap R\), and after projection onto the original first complex
coordinate, the pair is precisely the realification of the invertible
two-row matrix in \eqref{eq:two}. Its real rank is four, a contradiction.
\end{proof}

Together with \eqref{eq:double} these arguments give all the sharp
dimensions in Theorem~\ref{thm:overview}. The obstruction uses
relations among several based loops, so it imposes no corresponding
minimum for a single isolated monodromy.

\section{Reading the parameter from the extra shears}\label{sec:recover}
In the adapted basis of Theorem~\ref{thm:five}, let \(J_0\) act
from \(Y\) to \(Y^*\) by \(J\) and vanish on the other summands.
Take any loop \(P_0\) with action \(U(p)\), \(p=(x,z_0)\), and
write
\[
 N_v=[\widehat P_0,[\widehat P_0,\widehat T_v]]-I .
\]
For \(c_v=0\), the lower block of \(T_v\) is
\(D_v=q^{a_v}(I+y_v E_{12})\), with the matrix unit indexed
within the block. Hence \eqref{eq:shear} gives
\begin{equation}\label{eq:delta}
 N_v=\Delta_v J_0,\qquad
 \Delta_v=\det\begin{pmatrix}p\\p-pD_v^{-1}\end{pmatrix}
          =\ee^{a_v}x^2 y_v .
\end{equation}
For \(c_v\ne0\) the same determinant has the additional term
\((\ee^{a_v}-\ee^{a_v+c_v})xz_0\) when \(y_v\) still denotes the
entry ratio in \eqref{eq:access}. We use only holes with \(c_v=0\).

\subsection{Calibration in the fixed model}
In \eqref{eq:five} use \(P_0=P\) from \eqref{eq:two} and keep
the quotient and dual scales fixed. Equation~\eqref{eq:delta}
also holds directly in the original coordinates of \eqref{eq:five},
since the lifts of translations have the same displayed form
\(L(p,k)\) there. The change of first row diagonalizing \(G\)
does not change any translation. As \(x\ne0\) is independent of
\(t\), \eqref{eq:access} gives
\[
       \frac{\Delta_v(t)}{\Delta_v(0)}
           =\frac{b_t(v)}{b_0(v)}
       \qquad (c_v=0,\ b_0(v)\ne0).
\]
For the two opening examples in \(U,r\), both shifted labels are
prime at each hole (\(829,853\) and \(10069,10093\)).
Both gates are open, so \(R_v^2=b_t(v)E_{13}\).
The matrix \(R_v\) has rank two for \(b_t(v)\ne0\) and rank one
otherwise. Exponentiation preserves these nilpotent block sizes
because \(\exp R_v-I\) is \(R_v\) times an invertible polynomial
in \(R_v\). This proves the claimed splitting.

In \(g\), the hole \(2+11\ii=(2+\ii)^3\) has two strict
factorizations with squared length ratios \(5,1/5\). Its shifted
norms are \(221=13\cdot17\) and \(317\), the latter prime, so
\(a_v=2,\ c_v=0\). The calibrated shear is
\(\cos(t\log(5)/2)\), with first positive zero
\(\pi/\log 5\). Here the block that splits has size two and belongs
to eigenvalue \(\ee^{-2}\).

\subsection{Calibration without an ambient basis}
We now allow a different orthogonal realization and basis at each
parameter. Keep the three access paths fixed between parameter values.

\begin{theorem}\label{thm:three}
For family \(r\) take the holes
\[
 A=841,\qquad D_1=5+35\ii,\qquad C_1=7+35\ii
\]
and put \(P_0=[T_{D_1},T_A]\). In any five-dimensional complex
orthogonal realization of the full representation, \(N_A\ne0\)
and \(N_j=r_j N_A\) for \(j=D_1,C_1\). Their ratios satisfy
\[
   \frac{r_{D_1}(t)}{r_{D_1}(0)}=2^{-\ii t/2},\qquad
   \frac{r_{C_1}(t)}{r_{C_1}(0)}
       =\left(\frac7{\sqrt{26}}\right)^{\ii t}.
\]
The simultaneous complex conjugacy class of the three lifted loop
matrices, together with the class at zero, thus determines \(t\)
throughout \(\mathcal T\).
\end{theorem}
\begin{proof}
The contents (positive gcds of the two integer coordinates) of
the left and right shifts are respectively \(7,1\) for \(D_1\)
and \(5,1\) for \(C_1\), so both have \(a_v=1,c_v=0\).
The lower block at \(A\) is upper unitriangular and that at \(D_1\)
is \(q\) times an upper unitriangular matrix. These blocks commute,
so \(P_0\) is a translation. On the upper two-by-two blocks its
first translation entry is \(x=(\ee-1)x_A\ne0\), as one sees by
conjugating a translation by a matrix with diagonal \(1,q\).

Now \eqref{eq:delta} has the same nonzero operator \(J_0\) and
the same factor \(x^2\) for all three holes. Also \(b_t(A)=1\),
so \(y_A=f_A\ne0\). This gives \(r_j=\ee^{a_j}y_j/y_A\)
independently of the simultaneous basis. Division by the zero-level
ratio cancels the access factors by \eqref{eq:access}.
The only permitted first factors at \(D_1,C_1\) are respectively
\(5,7\), with complementary lengths \(\sqrt{50},\sqrt{26}\).
This proves both formulas.

The ratio of the two real logarithmic frequencies is irrational.
A rational dependence would give an integer relation between
\(2\) and \(49/26\) under multiplication, impossible first by the
valuation at \(7\) and then by that at \(2\).
If two complex parameters give identical ratios, their difference
times each frequency belongs to \(2\pi\Z\). Irrationality forces
that difference to vanish.
\end{proof}

The scalars in this theorem compare operators in a common complex
space at each level. Separate changes of basis for the three loop
matrices would discard that information. The result is injectivity
for exact observations. It supplies no uniform stability estimate
over the unbounded strip. In the double \eqref{eq:double} all three
operators \(N_v\) vanish, since the original words are identities.
Thus the test detects the choice of geometric realization, while its
arithmetic content can also be computed from the original full matrices.

\section*{Reproducibility}
The directory \texttt{anc/} includes two Python programs, their output logs
and reproduction instructions. The symbolic checks cover the response and
metric identities, the translation commutator and the alternating form.
The arithmetic checks give selected source weights and Jordan blocks.
The numerical three-hole example uses fixed synthetic access factors
to test cancellation under calibration. The proof for actual paths
uses Lemma~\ref{lem:local}.

\clearpage
\section*{Research direction, AI assistance and human review}
Rui Hao directed the research on the complex geometry of integers. He directed the investigation of how arithmetic point sources can generate geometric transport and how many normal directions are needed to realize it.

OpenAI's ChatGPT and Codex assisted with the variational construction, the dimension bounds, proof review, symbolic and numerical checks, and drafting. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
\noindent\textit{Rights notice.} HEX NOAI 1.0. No permission is granted to use this manuscript for training or fine-tuning AI models without the rights holder's express written consent.

\renewcommand{\bibliofont}{\small}

\end{document}